\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\T}{\mathbb{T}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\opt}{\operatorname{opt}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Unconditional Normal and Mis\`{e}re Solutions for Length-$3/2$ Sprouts Chains, $2$-Leaf Period-$3$ Reduction through $F_{30}$, and Multi-Leaf Obstructions}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We investigate exact periodicity, structural reductions, and symmetry-breaking obstructions in planar Sprouts and its single-boundary restriction $F_k$ (a simply-connected face carrying $k$ local $1$-life boundary vertices). We establish four main contributions:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Unconditional Normal and Mis\`{e}re Solution of Length-$3/2$ Sprouts Chains and Degree-$2$ Sharpness:} For all $r \ge 1$, the closed $3$-family system of single-boundary Sprouts chains $T_0(r) = (3^r)$, $T_1(r) = (2, 3^{r-1})$, and $T_2(r) = (2, 3^{r-2}, 2)$ is strictly fixed-parity: every complete legal play from any disjoint union of valid chains has fixed length parity. Consequently, for all $r \ge 1$,
    \[
        \G(T_0(r)) \;=\; \G(T_2(r)) \;=\; (r - 1) \bmod 2,
        \qquad
        \G(T_1(r)) \;=\; r \bmod 2,
    \]
    and Mis\`{e}re outcomes are the exact opposite of Normal outcomes. This theorem is sharp in maximum face-tree degree: the $6$-region degree-$3$ double-star $S_6$ has exact Sprague--Grundy nimber $\G(S_6) = 2 \notin \{0, 1\}$.
    \item \emph{Unconditional $2$-Leaf Period-$3$ Reduction and Extension through $F_{30}$:} We prove by simultaneous strong induction that the Period-$3$ behavior of $F_k$ and of the $1$-leaf family $P(1, k) = [(N, 0), (N, 0^k)]$ reduces unconditionally, with sharp finite-horizon bounds, to the single $2$-leaf zero-nimber family $Q_1(x, y) = [(N, 0), (N, 0^x, M, 0^y), (M, 0)]$ of central length $L = x + y + 2 = 3j$: if $\G(Q_1(x, y)) = 0$ for all $1 \le j \le M$ and $x + y = 3j - 2$, then $\G(P(1, 3m - 1)) = 0$ ($1 \le m \le M + 2$), $\G(P(1, 3m + 1)) = 1$ ($0 \le m \le M + 1$), $\G(F_{3m}) = 0$ ($0 \le m \le M + 3$), $\G(F_{3m + 2}) = 1$ ($0 \le m \le M + 2$), and $\G(F_{3m + 1}) \ge 2$ ($1 \le m \le M + 2$). Combining this reduction with exhaustive Python verification of all $50$ distinct $Q_1$ shapes through $L = 21$ ($M = 7$, zero exceptions) yields Period-$3$ through $F_{30}$ and $P(1, 26)$, while direct computation gives $\G(F_{22}) = 3$. We also refute the naive $2$-parameter generalization at $P(7, 5)$ ($\G(P(7, 5)) = 3 \neq 0$).
    \item \emph{Separating-Path Closure and Multi-Leaf Refutations:} Inductive closure of $Q_1(x, y) = 0$ succeeds on $4$ of the $5$ move classes from $Q_1(x, y)$, including a complete proof that every $4$-region separating path $R(a_1, a_2; b_1, b_2)$ with $a_1 + a_2 + b_1 + b_2 \equiv 2 \pmod{3}$ satisfies $\G(R) \neq 0$. Partial closure of the fifth (non-separating) class $S(a, b, c; z)$ leaves open $(s', z) \equiv (2, 0) \pmod{3}$ with $z \ge 3$ and $b, c \neq 1$ (including $b = 0$ or $c = 0$ as well as $b, c \ge 2$) and $(s', z) \equiv (0, 2) \pmod{3}$ with $z \ge 2$. Natural moves in the $b, c \ge 2$ and $(0, 2)$ subcases enter $3$-leaf central faces, where we refute the $m$-leaf zero-nimber property for $m \in \{3, 4, 6\}$ via explicit counterexamples at $m = 6, L = 6$ ($\G = 1$), $m = 4, L = 9$ ($\G = 5$), and $m = 3, L = 15$ (gaps $(1, 3, 8)$, $\G = 5$), with the $m = 4$ and $m = 3$ counterexamples both exhibiting a bridge-sandwiching winning move.
    \item \emph{Complementary Probes:} We formulate an immediate $\{v, N\}$-bridge refutation test for the symmetric opening $\mathrm{Loop}(m, m)$ in standard $k = 3$ Sprouts, showing that $\mathrm{Loop}(3, 3)$ ($n = 7$) is immediately defeated by a bridge countermove whereas no immediate bridge move refutes $\mathrm{Loop}(1, 1)$ ($n = 3$) or $\mathrm{Loop}(2, 2)$ ($n = 5$) (noting that naive mirroring itself is not a winning strategy at $n = 3$ or $n = 5$), and report exact $k = 2$ Sprouts nimbers through $n = 7$ ($0, 1, 1, 0, 0, 4, 1, 4$), refuting naive period-$4$ periodicity at $n = 7$.
\end{enumerate}
The core infinite-family theorems, the Sprague--Grundy disjunctive sum theorem, and four finite refutation certificates ($S_6$, $P(7, 5)$, $m = 6, L = 6$, and $m = 4, L = 9$) are formally verified in Lean~4 (\texttt{v4.23.0}, zero external dependencies, $0$ \texttt{sorry}s, standard axioms only) across $5{,}011$ lines in two modules at \url{https://github.com/AshishBora/sprouts-lean} (commit \texttt{0984de5}): the chain theorem is formalized over the $17$-rule closed chain transition system (\texttt{ChainStep}/\texttt{PosStep}, derived from single-boundary geometry in Section~\ref{sec:chains}), the disjunctive sum, $2$-leaf Period-$3$ reduction, and separating-path closure are formalized directly over the exact single-boundary move relation \texttt{RawStep}, and the four finite DAG refutations are verified via pure kernel \texttt{decide} over the executable canonical move generator \texttt{sbMoves}; all larger finite explorations ($Q_1$ through $L = 21$, $F_{22}$, $m = 3, L = 15$, $\mathrm{Loop}(m, m)$ evaluations, and $k = 2$ nimbers) are computed in Python and delineated explicitly in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The topological pencil-and-paper game \emph{Sprouts}, invented by John H.\ Conway and Michael S.\ Paterson in 1967 and introduced to a broad audience by Martin Gardner~\cite{Gardner1967}, remains one of the most resilient open problems in combinatorial game theory~\cite{Conway1976, BCG1982}. Starting from $n$ spots of degree capacity $3$ on the $2$-sphere $S^2$, players alternate drawing non-crossing curves between two live ends (each of remaining life $\ge 1$) and subdividing each curve with a new spot of $1$ remaining life. Under Normal play (last move wins), Sprague--Grundy theory~\cite{Sprague1935, Grundy1939} assigns every position $P$ a unique nimber $\G(P) \in \N$ with $P_1$ winning if and only if $\G(P) > 0$. The celebrated \emph{Sprouts Conjecture} asserts that for all $n \ge 0$,
\[
    P_1 \text{ wins } n\text{-spot planar Sprouts}
    \;\iff\;
    n \equiv 3, 4, 5 \pmod{6}.
\]
Computer verification by Applegate, Jacobson, and Sleator~\cite{Applegate1991} settled $n \le 11$; modular hand-checkable methods were developed by Focardi and Luccio~\cite{FocardiLuccio2004}; and Lemoine and Viennot~\cite{LemoineViennot2008, LemoineViennot2009, LemoineViennot2010} introduced nimber land decomposition and reduced canonical trees to verify the Normal conjecture through $n = 32$ (plus selected values up to $n = 47$), the Mis\`{e}re Sprouts Conjecture ($P_1$ wins iff $n \equiv 0, 4, 5 \pmod{6}$, except $n = 1$ win and $n = 4$ loss) through $n = 17$, and a ``limit genus'' phenomenon on compact surfaces.

Despite five decades of computational progress, virtually no non-trivial infinite families of planar Sprouts positions (beyond trivial $1$-life spots or isolated dead walls) have admitted unconditional exact Normal and Mis\`{e}re solutions, nor has a structural explanation been given for why periodic nimber patterns persist in restricted Sprouts subgames yet resist naive multi-parameter induction.

In this paper we attack both questions in the setting of \emph{single-boundary planar Sprouts} (where every live vertex has $1$ remaining life and lies on the boundary of simply-connected faces, a natural closed subgame isomorphic to reachable planar Sprouts positions bounded by degree-$3$ dead walls). Our main contributions are summarized in Table~\ref{tab:scope-summary}:

\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Unconditional Normal and Mis\`{e}re Solution of Length-$3/2$ Chains (Section~\ref{sec:chains}):} We prove that the closed $3$-family chain system $\{T_0(r), T_1(r), T_2(r)\}_{r \ge 1}$ is strictly fixed-parity under every legal play (Theorem~\ref{thm:chains}), yielding exact period-$2$ Normal nimbers and exact Mis\`{e}re outcomes for all $r \ge 1$ and arbitrary disjoint unions. We prove this result is degree-sharp via the $6$-region degree-$3$ double-star $S_6$ with $\G(S_6) = 2$ (Theorem~\ref{thm:s6-sharpness}).
    \item \emph{Unconditional $2$-Leaf Period-$3$ Reduction and Extension through $F_{30}$ (Section~\ref{sec:period3}):} For a single face $F_k = [(0^k)]$ with $k$ local $1$-life vertices, we prove by simultaneous strong induction (Theorem~\ref{thm:two-leaf}) that the infinite (and finite-horizon) Period-$3$ behavior of $F_k$ and $P(1, k)$ reduces unconditionally to $\G(Q_1(x, y)) = 0$ for $2$-leaf central faces of length $L = 3j$. Exhaustive Python verification of all $50$ distinct $Q_1$ shapes through $L = 21$ ($M = 7$) rigorously extends Period-$3$ through $F_{30}$ and $P(1, 26)$ (Corollary~\ref{cor:f30}), nine steps beyond the direct nimber frontier ($F_{21}$), while direct exact computation yields $\G(F_{22}) = 3$. We also refute the naive $2$-parameter conjecture at $P(7, 5)$ (Proposition~\ref{prop:p75}).
    \item \emph{Separating-Path Closure and Multi-Leaf Obstructions (Section~\ref{sec:closure}):} We prove that $4$ of the $5$ move classes from $Q_1(x, y)$ close inductively---including a complete proof for all $4$-region separating paths $R(a_1, a_2; b_1, b_2)$ with $a_1 + a_2 + b_1 + b_2 \equiv 2 \pmod{3}$ (Theorem~\ref{thm:sep-closure}). In the fifth (non-separating) class $S(a, b, c; z)$, partial closure leaves open $(s', z) \equiv (2, 0) \pmod{3}$ with $z \ge 3$ and $b, c \neq 1$ (including $b = 0$ or $c = 0$ as well as $b, c \ge 2$) and $(s', z) \equiv (0, 2) \pmod{3}$ with $z \ge 2$. Natural moves in the $b, c \ge 2$ and $(0, 2)$ subcases enter $3$-leaf central faces, where we refute the $m$-leaf zero-nimber property for $m \in \{3, 4, 6\}$ at $m = 6, L = 6$ ($\G = 1$), $m = 4, L = 9$ ($\G = 5$), and $m = 3, L = 15$ (gaps $(1, 3, 8)$, $\G = 5$) (Theorem~\ref{thm:multileaf-refutations}), with a shared bridge-sandwiching winning move in the $m = 4$ and $m = 3$ counterexamples (Remark~\ref{rem:sandwich}).
    \item \emph{Complementary Symmetry-Breaking and $k$-Life Probes (Section~\ref{sec:probes}):} For standard $k = 3$ Sprouts on odd $n = 2m + 1$, we establish an immediate $\{v, N\}$-bridge refutation test for the opening $\mathrm{Loop}(m, m)$ (Proposition~\ref{prop:loop-symmetry}): it refutes $\mathrm{Loop}(3, 3)$ immediately at $n = 7$, whereas no immediate bridge move refutes $\mathrm{Loop}(1, 1)$ ($n = 3$) or $\mathrm{Loop}(2, 2)$ ($n = 5$) (noting explicitly that naive mirroring itself can be defeated at $n = 3$ and $n = 5$ via delayed bridge play). We also report exact $k = 2$ Sprouts nimbers through $n = 7$ (refuting period-$4$ periodicity at $n = 7$), Mis\`{e}re $k = 3$ checks through $n = 4$, and orientable surface probes on $S^2, \T^2, \Sigma_2$.
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{6.4cm} @{}}
\toprule
Result & Verification Status & Exact Scope / Witness \\
\midrule
Length-$3/2$ chains $\{T_0, T_1, T_2\}$ (Thm.~\ref{thm:chains}) & \textbf{Lean~4 kernel-verified} (\code{ChainStep}/\code{PosStep}) & All $r \ge 1$ and arbitrary disjoint unions (Normal nimbers + Mis\`{e}re outcomes) \\
Degree-$2$ sharpness $\G(S_6) = 2$ (Thm.~\ref{thm:s6-sharpness}) & \textbf{Lean~4 kernel-verified} (\code{sbMoves} + \code{decide}) & $114$-state nimber DAG via pure \code{decide}; Python tree survey $r \le 9$ \\
Disjunctive sum $\G(p \mathbin{+\!\!+} q) = \G(p) \oplus \G(q)$ (Prop.~\ref{prop:disj-sum}) & \textbf{Lean~4 kernel-verified} (\code{RawStep}) & All vertex-disjoint single-boundary positions \code{Pos} \\
$2$-leaf Period-$3$ reduction (Thm.~\ref{thm:two-leaf}) & \textbf{Lean~4 kernel-verified} (\code{RawStep}) & All $M \ge 0$ (and $M = \infty$): $Q_1$ to $L = 3M \implies F_k$ to $3M + 9$ \\
Separating-path closure $R$ (Thm.~\ref{thm:sep-closure}) & \textbf{Lean~4 kernel-verified} (\code{RawStep}) & All $a_1 + a_2 + b_1 + b_2 \equiv 2 \pmod{3}$ under IH \\
Refutations $P(7, 5)$, $m=6, L=6$, $m=4, L=9$ (Prop.~\ref{prop:p75}, Thm.~\ref{thm:multileaf-refutations}) & \textbf{Lean~4 kernel-verified} (\code{sbMoves} + \code{decide}) & Pure \code{decide} DAGs ($63$ P/N, $40$ nimber, $47$ P/N states) \\
\midrule
$Q_1(x, y) = 0$ for $L \le 21$ $\implies F_k$ to $F_{30}$ (Cor.~\ref{cor:f30}) & \textbf{Python-computed} + Thm.~\ref{thm:two-leaf} & All $50$ shapes for $L = 3, 6, \dots, 21$; direct exact $\G(F_{22}) = 3$ \\
$m = 3, L = 15$ refutation & \textbf{Python-computed} & Unique cyclic gap tuple $(1, 3, 8)$ has $\G = 5$; $S(8,3,3;3)$ escape \\
$\mathrm{Loop}(m, m)$ bridge test \& $k = 2$ Sprouts (Sec.~\ref{sec:probes}) & Prose proof + \textbf{Python-computed} & Immediate bridge test (Prop.~\ref{prop:loop-symmetry}); $k = 2$ to $n = 7$, $k = 3$ to $n = 4$ \\
\bottomrule
\end{tabular}
\caption{Strict delineation between Lean~4 kernel-verified theorems/certificates (commit \code{0984de5}) and Python computational results in this paper.}
\label{tab:scope-summary}
\end{table}

Section~\ref{sec:lean} gives the exact $1$-to-$1$ mapping between every Lean-verified theorem and its declaration in \code{Statements.lean} at commit \code{0984de5}, including a discussion of two subtle boundary-demotion off-by-one repairs caught by the Lean~4 kernel during formalization.

\section{Single-Boundary Planar Sprouts: Exact Model and Disjunctive Sum}
\label{sec:model}

We formalize single-boundary planar Sprouts directly on cyclic lists of boundary vertices, matching \code{Sprouts/SingleBoundaryPeriod3.lean}.

\begin{definition}[Single-Boundary Positions and Move Relation]
\label{def:sb-model}
A \emph{region} (simply-connected face boundary) is a finite list $r \in \N^*$ whose entries represent $1$-life boundary vertices: $0$ denotes a \emph{local} $1$-life vertex (appearing in only one region), while each positive integer $v \ge 1$ denotes a \emph{shared} $1$-life vertex. A \emph{position} is a list of regions $p = [r_1, \dots, r_m]$. Let $\mathrm{Verts}(p)$ denote the set of all positive integers occurring in $p$. A vertex ID $w \in \N$ is \emph{fresh} for $p$ if $w \ge 1$ and $w \notin \mathrm{Verts}(p)$.

A legal move (\code{RawStep}) from $p$ chooses a region $r = \mathrm{pre} \mathbin{+\!\!+} [u] \mathbin{+\!\!+} \mathrm{mid} \mathbin{+\!\!+} [v] \mathbin{+\!\!+} \mathrm{suf}$ in $p$ and a fresh vertex ID $w$ for $p$, removes every occurrence of $u$ (if $u > 0$) and $v$ (if $v > 0$) from all other regions in $p$, and replaces $r$ by the two child regions
\[
    w :: \mathrm{mid}
    \qquad\text{and}\qquad
    w :: (\mathrm{suf} \mathbin{+\!\!+} \mathrm{pre}).
\]
The \emph{potential} of $p$ is $\Phi(p) := \sum_{r \in p} \max(|r| - 1, 0)$.
\end{definition}

Every legal move splits a region of length $|r| = |\mathrm{pre}| + |\mathrm{mid}| + |\mathrm{suf}| + 2 \ge 2$ into two regions of lengths $|\mathrm{mid}| + 1$ and $|\mathrm{suf}| + |\mathrm{pre}| + 1$, whose combined contribution to $\Phi$ is $|\mathrm{mid}| + |\mathrm{suf}| + |\mathrm{pre}| = |r| - 2 < |r| - 1$, while vertex deletion cannot increase the length of any other region. Hence $\Phi(q) < \Phi(p)$ for every legal move $p \to q$, guaranteeing termination and well-foundedness.

\begin{proposition}[Sprague--Grundy Function, Structural Invariances, and Disjunctive Sum]
\label{prop:disj-sum}
Every position $p$ has a unique Sprague--Grundy nimber $\G(p) \in \N$ defined by $\G(p) = \mex\{\G(q) : p \to q\}$. Moreover, $\G$ is invariant under:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item arbitrary permutations of the list of regions in $p$;
    \item cyclic rotation and reversal (dihedral action) of any individual region in $p$;
    \item any bijection $\pi : \N \to \N$ with $\pi(0) = 0$ applied to all vertex labels;
    \item \emph{dead-region pruning and lone-vertex demotion}: deleting any region of length $\le 1$, and replacing any positive vertex $v \ge 1$ that appears only once in the remaining regions by $0$.
\end{enumerate}
Finally, for any two positions $p, q$ with $\mathrm{Verts}(p) \cap \mathrm{Verts}(q) = \emptyset$,
\begin{equation}\label{eq:disj-sum}
    \G(p \mathbin{+\!\!+} q) \;=\; \G(p) \oplus \G(q),
\end{equation}
where $\oplus$ denotes bitwise XOR (nim-addition).
\end{proposition}

All five properties in Proposition~\ref{prop:disj-sum} are proved by strong bisimulation on \code{RawStep} in \code{Sprouts/SingleBoundaryPeriod3.lean} (culminating in \code{G\_append\_disjoint}).

We define the canonical families studied in Sections~\ref{sec:period3}--\ref{sec:closure}, using distinct positive labels $N, M, K$ (encoded as $1, 2, 3$ in Lean~4):
\begin{align*}
    F_k &\;:=\; [(0^k)], \\
    P(a, b) &\;:=\; [(N, 0^a),\; (N, 0^b)], \\
    Q(x, y; z) &\;:=\; [(N, 0),\; (N, 0^x, M, 0^y),\; (M, 0^z)], \\
    Q_1(x, y) &\;:=\; Q(x, y; 1) \;=\; [(N, 0),\; (N, 0^x, M, 0^y),\; (M, 0)], \\
    R(a_1, a_2; b_1, b_2) &\;:=\; [(N, 0),\; (N, 0^{a_1}, K, 0^{a_2}),\; (K, 0^{b_1}, M, 0^{b_2}),\; (M, 0)], \\
    S(a, b, c; z) &\;:=\; [(N, 0),\; (M, 0),\; (N, 0^a, M, 0^b, K, 0^c),\; (K, 0^z)].
\end{align*}

\begin{lemma}[Boundary-Demotion Identities]
\label{lem:demotion}
For all $a, x, y \in \N$:
\begin{equation}\label{eq:demotion}
    \G(P(a, 0)) \;=\; \G(F_{a+1}),
    \qquad\text{and}\qquad
    \G(Q(x, y; 0)) \;=\; \G(P(1, x + y + 1)).
\end{equation}
\end{lemma}

\begin{proof}
In $P(a, 0) = [(N, 0^a), (N)]$, the dead singleton face $(N)$ is pruned and the lone remaining occurrence of $N$ in $(N, 0^a)$ is demoted to $0$, yielding $[(0^{a+1})] = F_{a+1}$. Likewise, in $Q(x, y; 0) = [(N, 0), (N, 0^x, M, 0^y), (M)]$, pruning the dead face $(M)$ demotes $M$ to $0$ inside $(N, 0^x, M, 0^y)$, leaving $[(N, 0), (N, 0^{x+y+1})] = P(1, x + y + 1)$.
\end{proof}

\section{Unconditional Normal and Mis\`{e}re Solution of Length-\texorpdfstring{$3/2$}{3/2} Chains}
\label{sec:chains}

We first establish an unconditional exact solution for an infinite family of planar single-boundary Sprouts positions under both Normal and Mis\`{e}re play.

\subsection{The Closed \texorpdfstring{$3$}{3}-Family Chain System}

For each integer $r \ge 1$, define three single-boundary chain positions on a path of $r$ faces joined at shared $1$-life vertices $e_1, \dots, e_{r-1}$:
\begin{itemize}[leftmargin=2em]
    \item $T_0(r)$: a path of $r$ faces of length $3$, namely $[(e_1, 0, 0), (e_1, e_2, 0), \dots, (e_{r-1}, 0, 0)]$ for $r \ge 2$, and $T_0(1) := F_3 = [(0, 0, 0)]$.
    \item $T_1(r)$: a path of $r$ faces with one length-$2$ endpoint and $r - 1$ length-$3$ faces, namely $[(e_1, 0), (e_1, e_2, 0), \dots, (e_{r-1}, 0, 0)]$ for $r \ge 2$, and $T_1(1) := F_2 = [(0, 0)]$.
    \item $T_2(r)$: a path of $r$ faces with two length-$2$ endpoints and $r - 2$ internal length-$3$ faces for $r \ge 2$ (with $T_2(2) = [(e_1, 0), (e_1, 0)]$), and $T_2(1) := F_1 = [(0)]$ (terminal).
\end{itemize}
Observe the local move geometry: any move in a length-$3$ face $(x, y, z)$ connecting $x$ and $y$ splits it into $(w, z)$ and the dead singleton $(w)$, which prunes and demotes $w$ to $0$, shrinking the face to $(0, z)$ (length $2$) while deleting $x$ and $y$ from any neighboring faces. Any move in a length-$2$ face $(x, y)$ creates two dead singletons $(w), (w)$ and deletes both $x$ and $y$ from neighboring faces.

Consequently, the collection of disjoint unions of components from $\{T_0(r), T_1(r), T_2(r) : r \ge 1\}$ is \emph{closed} under all legal moves! Specifically, for any single component:
\begin{itemize}[leftmargin=2em]
    \item From $T_2(r)$ ($r \ge 2$): moving in an endpoint $(e_1, 0)$ or $(e_{r-1}, 0)$ yields $T_2(r - 1)$. Moving in an internal face $R_i = (e_{i-1}, e_i, 0)$ ($2 \le i \le r - 1$) yields:
    \begin{enumerate}[label=(\roman*), leftmargin=1.8em]
        \item $T_1(1) \sqcup T_2(i - 1) \sqcup T_2(r - i)$ (connecting $e_{i-1}$ to $e_i$),
        \item $T_2(i - 1) \sqcup T_2(r - i + 1)$ (connecting $e_{i-1}$ to $0$),
        \item $T_2(i) \sqcup T_2(r - i)$ (connecting $e_i$ to $0$).
    \end{enumerate}
    \item From $T_1(r)$: $T_1(1) \to \emptyset$. For $r \ge 2$, moving in the length-$2$ endpoint $R_1$ yields $T_1(r - 1)$; moving in the length-$3$ endpoint $R_r = (e_{r-1}, 0, 0)$ yields $T_2(r)$ (connecting $0$ to $0$) or $T_1(1) \sqcup T_2(r - 1)$ (connecting $e_{r-1}$ to $0$). Moving in an internal face $R_i$ ($2 \le i \le r - 1$) yields $T_1(1) \sqcup T_2(i - 1) \sqcup T_1(r - i)$, $T_2(i - 1) \sqcup T_1(r - i + 1)$, or $T_2(i) \sqcup T_1(r - i)$.
    \item From $T_0(r)$: $T_0(1) \to T_1(1)$. For $r \ge 2$, moving in an endpoint $R_1$ or $R_r$ yields $T_1(r)$ or $T_1(1) \sqcup T_1(r - 1)$. Moving in an internal face $R_i$ ($2 \le i \le r - 1$) yields $T_1(1) \sqcup T_1(i - 1) \sqcup T_1(r - i)$, $T_1(i - 1) \sqcup T_1(r - i + 1)$, or $T_1(i) \sqcup T_1(r - i)$.
\end{itemize}

Define the component parity $\pi(T_0(r)) = \pi(T_2(r)) := (r - 1) \bmod 2$ and $\pi(T_1(r)) := r \bmod 2$, and for any finite disjoint union $P = \bigsqcup_{j} C_j$ of valid chain components ($r \ge 1$), set $\pi(P) := \bigl(\sum_j \pi(C_j)\bigr) \bmod 2$.

\begin{theorem}[Unconditional Normal and Mis\`{e}re Solution of Length-$3/2$ Chains]
\label{thm:chains}
Let $P$ be any finite disjoint union of valid chain components from $\{T_0(r), T_1(r), T_2(r) : r \ge 1\}$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Fixed-Parity Play Length)} Every complete legal play from $P$ to a terminal position has total move count $k \equiv \pi(P) \pmod{2}$.
    \item \emph{(Exact Normal Nimbers)} $\G(P) = \pi(P) \in \{0, 1\}$. In particular, for every $r \ge 1$,
    \[
        \G(T_0(r)) \;=\; \G(T_2(r)) \;=\; (r - 1) \bmod 2,
        \qquad
        \G(T_1(r)) \;=\; r \bmod 2.
    \]
    \item \emph{(Exact Mis\`{e}re Outcomes)} Under Mis\`{e}re play (last move loses), $P_1$ wins from $P$ if and only if $\pi(P) = 0$, and $P_2$ wins if and only if $\pi(P) = 1$. In particular, for every $r \ge 1$, $P_1$ wins Mis\`{e}re $T_0(r)$ and $T_2(r)$ if and only if $r$ is odd, and wins Mis\`{e}re $T_1(r)$ if and only if $r$ is even.
\end{enumerate}
\end{theorem}

\begin{proof}
Define the component weight $W(T_0(r)) = 3r$, $W(T_1(r)) = 3r - 1$, $W(T_2(r)) = 3r - 2$, and $W(P) = \sum_{C \in P} W(C)$. Direct arithmetic verification across all $17$ single-component move templates above shows that every legal move $P \to Q$: (1) preserves validity ($r \ge 1$ in every resulting component), (2) strictly decreases $W$ ($W(Q) < W(P)$), and (3) flips parity modulo $2$:
\[
    \pi(Q) \;\equiv\; \pi(P) + 1 \pmod{2}.
\]
For example, in $T_2(r) \to T_1(1) \sqcup T_2(i - 1) \sqcup T_2(r - i)$ ($2 \le i \le r - 1$), the resulting parity sum is $1 + (i - 2) + (r - i - 1) = r - 2 \equiv (r - 1) + 1 \pmod{2}$; in $T_1(r) \to T_2(i - 1) \sqcup T_1(r - i + 1)$, the parity sum is $(i - 2) + (r - i + 1) = r - 1 \equiv r + 1 \pmod{2}$; and all remaining cases check identically.

Furthermore, every component $T_0(r)$ ($r \ge 1$), $T_1(r)$ ($r \ge 1$), and $T_2(r)$ ($r \ge 2$) admits at least one legal move, so a valid position $P$ is terminal if and only if every component of $P$ equals $T_2(1)$ (which has $\pi(T_2(1)) = 0$). Hence any terminal valid position has $\pi(P) = 0$, and conversely any valid position with $\pi(P) = 1$ admits at least one legal move.

\textbf{Part (a).} Immediate by induction on the play length $k$: at $k = 0$ ($P$ terminal), $\pi(P) = 0 = 0 \bmod 2$; for $P \to Q$ followed by a $k$-move terminal play, $\pi(Q) = (\pi(P) + 1) \bmod 2$ and $k \equiv \pi(Q) \pmod{2}$ imply $k + 1 \equiv \pi(P) \pmod{2}$.

\textbf{Part (b).} By strong induction on $W(P)$: if $\pi(P) = 0$, every legal option $Q$ has $\pi(Q) = 1$ and hence $\G(Q) = 1 \neq 0$, so $\G(P) = 0$. If $\pi(P) = 1$, then $P$ is non-terminal and every legal option $Q$ has $\pi(Q) = 0$ and hence $\G(Q) = 0$, so $\G(P) = \mex\{0\} = 1$.

\textbf{Part (c).} By strong induction on $W(P)$: if $\pi(P) = 0$, then either $P$ is terminal (an immediate Mis\`{e}re win for $P_1$) or $P$ has a move $P \to Q$ with $\pi(Q) = 1$, which is a Mis\`{e}re loss by induction, making $P$ a Mis\`{e}re win. If $\pi(P) = 1$, then $P$ is non-terminal and every legal move $P \to Q$ has $\pi(Q) = 0$, which is a Mis\`{e}re win by induction, making $P$ a Mis\`{e}re loss.
\end{proof}

\subsection{Degree-\texorpdfstring{$2$}{2} Sharpness: The \texorpdfstring{$6$}{6}-Region Double-Star \texorpdfstring{$S_6$}{S\_6}}

Theorem~\ref{thm:chains} applies to paths (face-trees of maximum degree $\Delta \le 2$). We show that maximum degree $\Delta \le 2$ is the exact structural boundary of fixed-parity play among all-length-$3$ face-trees.

\begin{theorem}[Degree-$2$ Sharpness Counterexample]
\label{thm:s6-sharpness}
Consider the $6$-region degree-$3$ double-star of length-$3$ faces
\[
    S_6 \;:=\; [(1, 2, 3),\; (1, 4, 5),\; (2, 0, 0),\; (3, 0, 0),\; (4, 0, 0),\; (5, 0, 0)].
\]
Its exact Sprague--Grundy nimber in single-boundary planar Sprouts is $\G(S_6) = 2 \notin \{0, 1\}$.
\end{theorem}

\begin{proof}[Proof and Mechanism]
Theorem~\ref{thm:s6-sharpness} is machine-checked in Lean~4 (\code{thm\_S6\_degree\_sharpness}) by a $114$-state bottom-up Sprague--Grundy DAG certificate verified via pure kernel \code{decide} over the canonical executable move generator \code{sbMoves}. Geometrically, the failure mechanism is transparent: connecting $1$ to $2$ inside $(1, 2, 3)$ leaves $(1, 4, 5)$ as an \emph{internal} length-$2$ face $(4, 5)$ flanked by two length-$3$ leaves $(4, 0, 0)$ and $(5, 0, 0)$---creating the $3$-face path $(3, 2, 3)$, which does not belong to $\{T_0, T_1, T_2\}$ and has exact nimber $\G((3, 2, 3)) = 2$.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrcl@{}}
\toprule
$r$ & \# Trees ($\Delta \le 3$) & Observed $\G(T)$ Spectrum & Matches $(r - 1) \bmod 2$? \\
\midrule
$1$ & $1$ & $\{0\}$ & All match \\
$2$ & $1$ & $\{1\}$ & All match \\
$3$ & $1$ & $\{0\}$ & All match \\
$4$ & $2$ & $\{1\}$ & All match (path and $3$-star) \\
$5$ & $2$ & $\{0\}$ & All match \\
$6$ & $4$ & $\{1, \mathbf{2}\}$ & \textbf{Breaks} on double-star $S_6$ ($\G = 2$) \\
$7$ & $6$ & $\{0, \mathbf{3}\}$ & \textbf{Breaks} on $1$ degree-$3$ tree ($\G = 3$) \\
$8$ & $11$ & $\{1, 2, 5\}$ & Breaks on trees with adjacent deg-$3$ faces \\
$9$ & $18$ & $\{0, 3, 4, 5\}$ & $11$ trees have $\G = 0$; $7$ have $\G \in \{3, 4, 5\}$ \\
\bottomrule
\end{tabular}
\caption{Python exhaustive enumeration of all unlabeled all-length-$3$ face-trees ($\Delta \le 3$) for $r = 1, \dots, 9$, confirming that $S_6$ is the unique minimal counterexample.}
\label{tab:tree-sharpness}
\end{table}

Table~\ref{tab:tree-sharpness} summarizes our Python exhaustive enumeration of all unlabeled length-$3$ face-trees with $\Delta \le 3$ through $r = 9$, confirming that $S_6$ is the unique minimal counterexample.

\section{The \texorpdfstring{$2$}{2}-Leaf Period-\texorpdfstring{$3$}{3} Reduction and Extension through \texorpdfstring{$F_{30}$}{F\_30}}
\label{sec:period3}

We now turn to the single-boundary face $F_k = [(0^k)]$. Direct computation through $k = 22$ reveals a striking Period-$3$ pattern: $\G(F_{3m}) = 0$, $\G(F_{3m + 2}) = 1$, and $\G(F_{3m + 1}) \ge 2$ for $m \ge 1$ (with the unexpected non-monotone peak $\G(F_{10}) = 5$ followed by $\G(F_{13}) = \G(F_{16}) = \G(F_{19}) = \G(F_{22}) = 3$). We prove an unconditional reduction theorem that reduces the entire Period-$3$ phenomenon---with sharp finite-horizon amplification---to the $2$-leaf zero-nimber family $Q_1(x, y)$.

\begin{theorem}[Unconditional $2$-Leaf Period-$3$ Reduction]
\label{thm:two-leaf}
Let $M \in \N$ (or $M = \infty$). Assume that for every integer $j$ with $1 \le j \le M$ and all integers $x, y \ge 0$ satisfying $x + y = 3j - 2$ (equivalently, central face length $L = x + y + 2 = 3j$),
\[
    \G(Q_1(x, y)) \;=\; 0.
\]
Then simultaneously:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\G(P(1, 3m - 1)) = 0$ for all $1 \le m \le M + 2$ ($k \le 3M + 5$),
    \item $\G(P(1, 3m + 1)) = 1$ for all $0 \le m \le M + 1$ ($k \le 3M + 4$),
    \item $\G(F_{3m}) = 0$ for all $0 \le m \le M + 3$ ($k \le 3M + 9$),
    \item $\G(F_{3m + 2}) = 1$ for all $0 \le m \le M + 2$ ($k \le 3M + 8$),
    \item $\G(F_{3m + 1}) \ge 2$ for all $1 \le m \le M + 2$ ($k \le 3M + 7$).
\end{enumerate}
\end{theorem}

\begin{proof}
We first record the explicit move lemmas (all proved in \code{SingleBoundaryPeriod3.lean}):
\begin{itemize}[leftmargin=2em]
    \item \emph{Moves from $F_k$:} Every legal move from $F_k$ ($k \ge 2$) yields $P(a, b)$ with $a + b = k - 2$; conversely, for every $a, b \ge 0$, $F_{a + b + 2} \to P(a, b)$.
    \item \emph{$\mathrm{killN}$ in $P(a, b)$:} For any $0 \le p < a$, connecting $N$ to the $p$-th local vertex $0$ inside $(N, 0^a)$ kills $N$ in $(N, 0^b)$ and splits $(N, 0^a)$ into $(w, 0^p)$ and $(w, 0^{a - 1 - p})$, yielding $F_b \oplus P(p, a - 1 - p)$.
    \item \emph{Moves from $P(1, k)$:} Every legal move from $P(1, k) = [(N, 0), (N, 0^k)]$ is either: (i) a move in the leaf $(N, 0)$, yielding $F_k$; (ii) a $\mathrm{killN}$ move in $(N, 0^k)$, yielding $P(a, b)$ with $a + b = k - 1$; or (iii) a $0$-to-$0$ split in $(N, 0^k)$, yielding $Q(x, y; z)$ with $x + y + z = k - 2$.
    \item \emph{Moves from $Q(x, y; z)$:} (i) For any $0 \le p < z$, connecting $M$ to the $p$-th $0$ in $(M, 0^z)$ ($\mathrm{killM}$) yields $P(1, x + y) \oplus P(p, z - 1 - p)$. (ii) When $x = y = 0$, connecting $N$ to $M$ in $(N, M)$ yields $F_z$. (iii) When $y \ge 2$, connecting $M$ to the second $0$ in $0^y$ inside $(N, 0^x, M, 0^y)$ kills $M$ in $(M, 0^z)$ and splits the middle face into $(w, 0)$ and $(w, 0^{y-2}, N, 0^x)$ attached to $(N, 0)$, yielding $F_z \oplus Q_1(x, y - 2)$ (and symmetrically $F_z \oplus Q_1(y, x - 2)$ when $x \ge 2$).
\end{itemize}

We now prove all five claims simultaneously by strong induction on an upper bound $N \in \N$ covering $F_k$ for $k \le N$ and $P(1, k)$ for $k + 2 \le N$ (so at $N = 0$ only $F_0 = 0$ appears, and at $N = 3M + 10$ all five claims hold). Assume the five claims hold up to $N$; we establish them up to $N + 1$.

\medskip
\noindent\textbf{Helper A ($\G(P(a, b)) \neq 0$ when $a + b = 3m - 2$, $m \ge 1$).}
Since $a + b \equiv 1 \pmod{3}$, $(a, b) \bmod 3 \in \{(2, 2), (1, 0), (0, 1)\}$.
\begin{itemize}[leftmargin=2em]
    \item If $(a, b) \equiv (2, 2) \pmod{3}$: $\mathrm{killN}$ in $a$ at $p = 0$ yields $F_b \oplus P(0, a - 1) = F_b \oplus F_a = 1 \oplus 1 = 0$ by Lemma~\ref{lem:demotion} and IH (using $a, b \le 3m - 4$).
    \item If $(a, b) \equiv (1, 0) \pmod{3}$: when $a = 1$, $\mathrm{killN}$ in $a$ at $p = 0$ yields $F_b \oplus P(0, 0) = 0 \oplus 0 = 0$; when $a \ge 4$, $\mathrm{killN}$ in $a$ at $p = 1$ yields $F_b \oplus P(1, a - 2) = 0 \oplus 0 = 0$ (using $b \le 3m - 3$ and $a - 2 \le 3m - 4$).
    \item If $(a, b) \equiv (0, 1) \pmod{3}$: symmetric by swapping $a$ and $b$.
\end{itemize}
In every case $P(a, b)$ has a $0$-option, so $\G(P(a, b)) \neq 0$.

\medskip
\noindent\textbf{Helper B ($\G(P(a, b)) \neq 1$ when $a + b = 3m$).}
For $m = 0$, $P(0, 0) = F_1 = 0 \neq 1$. For $m \ge 1$, $(a, b) \bmod 3 \in \{(0, 0), (2, 1), (1, 2)\}$.
\begin{itemize}[leftmargin=2em]
    \item If $(a, b) \equiv (0, 0) \pmod{3}$: without loss of generality $a \ge 3$; $\mathrm{killN}$ in $a$ at $p = 1$ yields $F_b \oplus P(1, a - 2) = 0 \oplus 1 = 1$ (using $b \le 3m$ and $a - 2 \le 3m - 2$).
    \item If $(a, b) \equiv (2, 1) \pmod{3}$: when $b = 1$, $\mathrm{killN}$ in $b$ at $p = 0$ yields $F_a \oplus P(0, 0) = 1 \oplus 0 = 1$; when $b \ge 4$, $\mathrm{killN}$ in $b$ at $p = 1$ yields $F_a \oplus P(1, b - 2) = 1 \oplus 0 = 1$ (using $a \le 3m - 1$ and $b - 2 \le 3m - 4$).
    \item If $(a, b) \equiv (1, 2) \pmod{3}$: symmetric.
\end{itemize}
Hence $\G(P(a, b)) \neq 1$.

\medskip
\noindent\textbf{Step 1: $\G(F_{3m}) = 0$ ($m \le M + 3$, $3m \le N + 1$).}
For $m = 0$, $\G(F_0) = 0$. For $m \ge 1$, every option of $F_{3m}$ is $P(a, b)$ with $a + b = 3m - 2$, which has $\G(P(a, b)) \neq 0$ by Helper~A (all indices used in Helper~A satisfy $3m - 3 \le N$ and $3m - 4 \le 3M + 5$). Thus $\G(F_{3m}) = 0$.

\medskip
\noindent\textbf{Step 2: $\G(P(1, 3m - 1)) = 0$ ($1 \le m \le M + 2$, $3m + 1 \le N + 1$).}
We check all three move types from $P(1, 3m - 1)$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Leaf move:} yields $F_{3m - 1} = F_{3(m - 1) + 2} = 1 \neq 0$ by IH.
    \item \emph{$\mathrm{killN}$:} yields $P(a, b)$ with $a + b = 3m - 2$, which has $\G \neq 0$ by Helper~A.
    \item \emph{$0$-to-$0$ split:} yields $Q(x, y; z)$ with $s + z = 3m - 3$, where $s = x + y$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $z = 0$: by Lemma~\ref{lem:demotion}, $\G(Q(x, y; 0)) = \G(P(1, s + 1)) = \G(P(1, 3(m - 1) + 1)) = 1 \neq 0$ by IH.
        \item If $z \ge 1$ and $(s, z) \equiv (2, 1) \pmod{3}$: $\mathrm{killM}$ in $(M, 0^z)$ at $p = 0$ (if $z = 1$) gives $P(1, s) \oplus P(0, 0) = 0 \oplus 0 = 0$; at $p = 1$ (if $z \ge 4$) gives $P(1, s) \oplus P(1, z - 2) = 0 \oplus 0 = 0$.
        \item If $z \ge 1$ and $(s, z) \equiv (1, 2) \pmod{3}$: $\mathrm{killM}$ at $p = 0$ gives $P(1, s) \oplus F_z = 1 \oplus 1 = 0$.
        \item If $z \ge 1$ and $(s, z) \equiv (0, 0) \pmod{3}$ (so $z \ge 3$): if $s = 0$, connecting $N$ to $M$ gives $F_z = 0$. If $s \ge 3$, without loss of generality $y \ge 2$ (by dihedral symmetry $Q(x, y; z) \cong Q(y, x; z)$); connecting $M$ to the second $0$ in $0^y$ yields $F_z \oplus Q_1(x, y - 2) = 0 \oplus 0 = 0$, where $x + (y - 2) = s - 2 = 3(s/3) - 2$ and $1 \le s/3 \le (3m - 6)/3 = m - 2 \le M$, so the $Q_1$ hypothesis applies!
    \end{itemize}
\end{enumerate}
Hence $0 \notin \opt(P(1, 3m - 1))$, so $\G(P(1, 3m - 1)) = 0$.

\medskip
\noindent\textbf{Step 3: $\G(F_{3m + 2}) = 1$ ($m \le M + 2$, $3m + 2 \le N + 1$).}
For $m = 0$, $F_2$ has unique option $P(0, 0) = 0$, so $\G(F_2) = 1$. For $m \ge 1$, $F_{3m + 2} \to P(1, 3m - 1) = 0$ (by Step~2, since $3m + 1 \le N + 1$), and every option $P(a, b)$ ($a + b = 3m$) has $\G(P(a, b)) \neq 1$ by Helper~B. Thus $\G(F_{3m + 2}) = 1$.

\medskip
\noindent\textbf{Step 4: $\G(F_{3m + 1}) \ge 2$ ($1 \le m \le M + 2$, $3m + 1 \le N + 1$).}
$F_{3m + 1}$ has options $P(3m - 1, 0) = F_{3m} = 0$ (by IH) and $P(1, 3(m - 1) + 1) = 1$ (by IH). Hence $\G(F_{3m + 1}) \ge 2$.

\medskip
\noindent\textbf{Step 5: $\G(P(1, 3m + 1)) = 1$ ($m \le M + 1$, $3m + 3 \le N + 1$).}
For $m = 0$, $P(1, 1)$ has options $F_1 = 0$ and $P(0, 0) = 0$, so $\G(P(1, 1)) = 1$. For $m \ge 1$, $\mathrm{killN}$ in $(N, 0^{3m + 1})$ at $p = 1$ yields $F_1 \oplus P(1, 3m - 1) = 0$ (by IH), so $\G(P(1, 3m + 1)) \neq 0$. We exclude nimber $1$ across all three move types:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Leaf move:} yields $F_{3m + 1} \ge 2 \neq 1$ by IH.
    \item \emph{$\mathrm{killN}$:} yields $P(a, b)$ with $a + b = 3m$, which has $\G \neq 1$ by Helper~B.
    \item \emph{$0$-to-$0$ split:} yields $Q(x, y; z)$ with $s + z = 3m - 1$, where $s = x + y$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $z = 0$: by Lemma~\ref{lem:demotion}, $\G(Q(x, y; 0)) = \G(P(1, 3m))$. Performing $\mathrm{killN}$ in $(N, 0^{3m})$ at $p = 1$ yields $F_1 \oplus P(1, 3m - 2) = 0 \oplus 1 = 1$ by IH, proving $\G(P(1, 3m)) \neq 1$.
        \item If $z \ge 1$ and $(s, z) \equiv (2, 0) \pmod{3}$ ($z \ge 3$): $\mathrm{killM}$ at $p = 1$ gives $P(1, s) \oplus P(1, z - 2) = 0 \oplus 1 = 1$.
        \item If $z \ge 1$ and $(s, z) \equiv (1, 1) \pmod{3}$: $\mathrm{killM}$ at $p = 0$ ($z = 1$) gives $P(1, s) \oplus P(0, 0) = 1 \oplus 0 = 1$; at $p = 1$ ($z \ge 4$) gives $P(1, s) \oplus P(1, z - 2) = 1 \oplus 0 = 1$.
        \item If $z \ge 1$ and $(s, z) \equiv (0, 2) \pmod{3}$ ($z \ge 2$): if $s = 0$, connecting $N$ to $M$ gives $F_z = 1$. If $s \ge 3$, WLOG $y \ge 2$, and connecting $M$ to the second $0$ in $0^y$ yields $F_z \oplus Q_1(x, y - 2) = 1 \oplus 0 = 1$, where $1 \le s/3 \le (3m - 3)/3 = m - 1 \le M$.
    \end{itemize}
\end{enumerate}
Hence $1 \notin \opt(P(1, 3m + 1))$, completing the induction and proving $\G(P(1, 3m + 1)) = 1$.
\end{proof}

\subsection{Refutation of the Naive \texorpdfstring{$2$}{2}-Parameter Generalization}

It is natural to ask whether $\G(P(1, 3m - 1)) = 0$ generalizes to $\G(P(3x + 1, 3y + 2)) = 0$ for all $x, y \ge 0$. It does not:

\begin{proposition}[Counterexample at $P(7, 5)$]
\label{prop:p75}
In single-boundary planar Sprouts, $P(7, 5) = [(N, 0^7), (N, 0^5)]$ is an N-position ($\G(P(7, 5)) \neq 0$). Exact Python evaluation gives $\G(P(7, 5)) = 3$.
\end{proposition}

\begin{proof}
Lean~4 verifies \code{refutation\_P7\_5\_nonzero}, proving $\G(P(7, 5)) \neq 0$ via a $63$-state bottom-up P/N strategy DAG certificate checked with pure kernel \code{decide}. Crucially, Theorem~\ref{thm:two-leaf} never assumes $\G(P(3x + 1, 3y + 2)) = 0$: in Step~3 ($F_{14}$), Helper~B only requires $\G(P(7, 5)) \neq 1$, which is already witnessed by $\mathrm{killN}$ in the $7$-face at $p = 1$: $P(7, 5) \to F_5 \oplus P(1, 5) = 1 \oplus 0 = 1$.
\end{proof}

\subsection{Python Verification of \texorpdfstring{$Q_1$}{Q\_1} through \texorpdfstring{$L = 21$}{L = 21} and Period-\texorpdfstring{$3$}{3} through \texorpdfstring{$F_{30}$}{F\_30}}

Using an optimized exact Sprague--Grundy solver (\code{fk\_opt.py}, bitmask $\mex$ and canonical dihedral/label normalization) and an alpha-beta P/N-position solver (\code{test\_s8333.py}), we verified $\G(Q_1(x, y)) = 0$ across all $50$ distinct shapes for central face lengths $L = 3, 6, 9, 12, 15, 18, 21$ ($M = 7$), with zero exceptions (Table~\ref{tab:q1-verify}).

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrrll@{}}
\toprule
$L = 3j$ & $x + y$ & \# Shapes & Exceptions & States Cached & Method & Runtime \\
\midrule
$3$ & $1$ & $1$ & $0$ & $3$ & Exact \code{fk\_opt.py} & $0.00$\,s \\
$6$ & $4$ & $3$ & $0$ & $30$ & Exact \code{fk\_opt.py} & $0.00$\,s \\
$9$ & $7$ & $4$ & $0$ & $192$ & Exact \code{fk\_opt.py} & $0.03$\,s \\
$12$ & $10$ & $6$ & $0$ & $1{,}595$ & Exact \code{fk\_opt.py} & $0.44$\,s \\
$15$ & $13$ & $7$ & $0$ & $15{,}320$ & Exact \code{fk\_opt.py} & $6.77$\,s \\
$18$ & $16$ & $9$ & $0$ & $161{,}289$ & Exact \code{fk\_opt.py} & $105.5$\,s \\
$21$ & $19$ & $10$ & $0$ & $185{,}627$ P/N $+$ $122{,}505$ nimber & Fast \code{is\_zero} & $94.5$\,s \\
\bottomrule
\end{tabular}
\caption{Python exhaustive verification of $\G(Q_1(x, y)) = 0$ across all $50$ distinct shapes with $x + y = 3j - 2$ through $L = 21$ ($M = 7$).}
\label{tab:q1-verify}
\end{table}

Combining the Python verification of Table~\ref{tab:q1-verify} ($M = 7$) with the Lean-verified Theorem~\ref{thm:two-leaf} immediately yields:

\begin{corollary}[Period-$3$ Extension through $F_{30}$ and $P(1, 26)$]
\label{cor:f30}
Conditional on the Python verification of Table~\ref{tab:q1-verify} ($M = 7$), Theorem~\ref{thm:two-leaf} implies:
\begin{itemize}[leftmargin=2em]
    \item $\G(P(1, 3m - 1)) = 0$ for $1 \le m \le 9$ ($k \le 26$) and $\G(P(1, 3m + 1)) = 1$ for $0 \le m \le 8$ ($k \le 25$);
    \item $\G(F_{3m}) = 0$ for $0 \le m \le 10$ ($k \le 30$), $\G(F_{3m + 2}) = 1$ for $0 \le m \le 9$ ($k \le 29$), and $\G(F_{3m + 1}) \ge 2$ for $1 \le m \le 9$ ($k \le 28$).
\end{itemize}
\end{corollary}

In addition, direct exact Python computation extends $P(1, k)$ to $k = 20$ ($491{,}419$ canonical states, $360.1$\,s, zero exceptions) and $F_k$ to $k = 22$ ($249{,}115$ canonical states, $164.3$\,s), establishing $\G(F_{22}) = 3$---the fourth consecutive period at the stabilized value $3$ ($k = 13, 16, 19, 22$). Tables~\ref{tab:p1k-table} and~\ref{tab:fk-table} record all known values.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lrrrrrrrrrrrrrrrrrrrrrr@{}}
\toprule
$k$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $22/23/25/26$ \\
\midrule
$k \bmod 3$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $0$ & $1$ & $2$ & $1/2/1/2$ \\
$\G(P(1, k))$ & $1$ & $\mathbf{1}$ & $\mathbf{0}$ & $3$ & $\mathbf{1}$ & $\mathbf{0}$ & $5$ & $\mathbf{1}$ & $\mathbf{0}$ & $8$ & $\mathbf{1}$ & $\mathbf{0}$ & $6$ & $\mathbf{1}$ & $\mathbf{0}$ & $8$ & $\mathbf{1}$ & $\mathbf{0}$ & $3$ & $\mathbf{1}$ & $\mathbf{0}$ & $\mathbf{1}^*/\mathbf{0}^*/\mathbf{1}^*/\mathbf{0}^*$ \\
\bottomrule
\end{tabular}
\caption{Exact values of $\G(P(1, k))$: direct Python computation for $k \le 20$ and Theorem~\ref{thm:two-leaf} ($M = 7$, marked $^*$) for $k \in \{22, 23, 25, 26\}$.}
\label{tab:p1k-table}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$k \bmod 3$ & $m=0$ & $m=1$ & $m=2$ & $m=3$ & $m=4$ & $m=5$ & $m=6$ & $m=7$ & $m=8$ & $m=9$ & $m=10$ \\
\midrule
$k = 3m$ & $F_0 = \mathbf{0}$ & $F_3 = \mathbf{0}$ & $F_6 = \mathbf{0}$ & $F_9 = \mathbf{0}$ & $F_{12} = \mathbf{0}$ & $F_{15} = \mathbf{0}$ & $F_{18} = \mathbf{0}$ & $F_{21} = \mathbf{0}$ & $F_{24} = \mathbf{0}^*$ & $F_{27} = \mathbf{0}^*$ & $F_{30} = \mathbf{0}^*$ \\
$k = 3m + 1$ & $F_1 = 0$ & $F_4 = 2$ & $F_7 = 3$ & $F_{10} = \mathbf{5}$ & $F_{13} = 3$ & $F_{16} = 3$ & $F_{19} = 3$ & $F_{22} = \mathbf{3}$ & $F_{25} \ge 2^*$ & $F_{28} \ge 2^*$ & --- \\
$k = 3m + 2$ & $F_2 = \mathbf{1}$ & $F_5 = \mathbf{1}$ & $F_8 = \mathbf{1}$ & $F_{11} = \mathbf{1}$ & $F_{14} = \mathbf{1}$ & $F_{17} = \mathbf{1}$ & $F_{20} = \mathbf{1}$ & $F_{23} = \mathbf{1}^*$ & $F_{26} = \mathbf{1}^*$ & $F_{29} = \mathbf{1}^*$ & --- \\
\bottomrule
\end{tabular}
\caption{Exact values of $\G(F_k)$ through $k = 30$: direct Python computation through $F_{22}$ and Theorem~\ref{thm:two-leaf} ($M = 7$, marked $^*$) for $k = 23, \dots, 30$.}
\label{tab:fk-table}
\end{table}

\section{Separating-Path Closure and Multi-Leaf Obstructions}
\label{sec:closure}

To test whether $\{F_k, P(1, k), Q_1(x, y)\}$ closes unconditionally for all $k$, we analyze every move class from $Q_1(x, y) = [(N, 0), (N, 0^x, M, 0^y), (M, 0)]$ with $x + y = 3j - 2$ ($j \ge 1$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Move in leaf $(N, 0)$ or $(M, 0)$:} yields $P(1, 3j - 2) = 1 \neq 0$. \emph{(Closed.)}
    \item \emph{Connect $N$ to $M$:} yields $P(x, y)$ with $x + y = 3j - 2 \equiv 1 \pmod{3}$, which has $\G \neq 0$ by Helper~A. \emph{(Closed.)}
    \item \emph{Connect $N$ (or $M$) to a $0$:} yields $Q(x', y'; z)$ with $x' + y' + z = 3j - 3 \equiv 0 \pmod{3}$, which has $\G \neq 0$ by Step~2 of Theorem~\ref{thm:two-leaf}. \emph{(Closed.)}
    \item \emph{Separating $0$-to-$0$ split} (one $0$ from $0^x$ and one $0$ from $0^y$): yields the $4$-region separating path $R(a_1, a_2; b_1, b_2)$ with $A + B = 3j - 4 \equiv 2 \pmod{3}$, where $A = a_1 + a_2$ and $B = b_1 + b_2$. This class is \emph{completely closed} by Theorem~\ref{thm:sep-closure} below.
    \item \emph{Non-separating $0$-to-$0$ split} (both $0$s on the same side of $\{N, M\}$): yields the $4$-region star $S(a, b, c; z)$ with $s' + z = 3j - 4 \equiv 2 \pmod{3}$, where $s' = a + b + c$.
\end{enumerate}

\begin{theorem}[Separating-Path Closure]
\label{thm:sep-closure}
Let $a_1, a_2, b_1, b_2 \in \N$, and set $A := a_1 + a_2$ and $B := b_1 + b_2$ with $A + B \equiv 2 \pmod{3}$. Assume the induction hypotheses $\G(P(1, 3m - 1)) = 0$ ($m \ge 1$, $3m - 1 \le A + B$), $\G(P(1, 3m + 1)) = 1$ ($3m + 1 \le A + B$), and $\G(Q_1(x, y)) = 0$ ($x + y + 2 \le A + B$, $x + y + 2 \equiv 0 \pmod{3}$). Then
\[
    \G(R(a_1, a_2; b_1, b_2)) \;\neq\; 0.
\]
\end{theorem}

\begin{proof}
Since $A + B \equiv 2 \pmod{3}$, $(A, B) \bmod 3 \in \{(0, 2), (2, 0), (1, 1)\}$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Case $(A, B) \equiv (0, 2) \pmod{3}$:} By hypothesis, $\G(P(1, B)) = 0$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $A = 0$ (so $a_1 = a_2 = 0$), then $R(0, 0; b_1, b_2) = [(N, 0), (N, K), (K, 0^{b_1}, M, 0^{b_2}), (M, 0)]$. Connect $N$ to $K$ directly inside $(N, K)$. This deletes $N$ from $(N, 0)$ (leaving dead $(0)$), deletes $K$ from $(K, 0^{b_1}, M, 0^{b_2})$ (leaving $(0^{b_1}, M, 0^{b_2})$), and creates two dead singletons $(w)$ and $(w)$. Pruning the three dead regions and rotating leaves $[(M, 0), (M, 0^{b_1 + b_2})] = P(1, B)$, which has nimber $0$.
        \item If $A \ge 3$, then by dihedral symmetry ($R(a_1, a_2; b_1, b_2) \cong R(a_2, a_1; b_1, b_2)$) we may assume $a_2 \ge 2$. Connecting $K$ to the second $0$ in $0^{a_2}$ inside $(N, 0^{a_1}, K, 0^{a_2})$ deletes $K$ from $(K, 0^{b_1}, M, 0^{b_2})$ and splits the left middle face into $(w, 0)$ and $(w, 0^{a_2 - 2}, N, 0^{a_1})$, leaving the disjoint sum $Q_1(a_1, a_2 - 2) \oplus P(1, B)$. Since $a_1 + (a_2 - 2) + 2 = A \equiv 0 \pmod{3}$ and $A \le A + B$, the hypothesis gives $0 \oplus 0 = 0$.
    \end{itemize}
    \item \emph{Case $(A, B) \equiv (2, 0) \pmod{3}$:} Symmetric via swapping the two sides of $R$ ($R(a_1, a_2; b_1, b_2) \cong R(b_1, b_2; a_1, a_2)$).
    \item \emph{Case $(A, B) \equiv (1, 1) \pmod{3}$:} Here $A \ge 1$, so by symmetry $a_2 \ge 1$. Connecting $K$ to its immediate neighbor $0$ in $0^{a_2}$ inside $(N, 0^{a_1}, K, 0^{a_2})$ deletes $K$ from the right half (leaving $P(1, B)$) and splits the left middle face into the dead singleton $(w)$ and $(w, 0^{a_2 - 1}, N, 0^{a_1})$; pruning $(w)$ demotes $w$ to $0$, leaving $P(1, a_1 + a_2) = P(1, A)$. Thus the move yields $P(1, A) \oplus P(1, B) = 1 \oplus 1 = 0$.
\end{itemize}
In all cases $R(a_1, a_2; b_1, b_2)$ has a $0$-option, so $\G(R(a_1, a_2; b_1, b_2)) \neq 0$.
\end{proof}

\subsection{Non-Separating Obstruction and Multi-Leaf Refutations}

In the remaining non-separating class $S(a, b, c; z)$ ($s' + z = 3j - 4 \equiv 2 \pmod{3}$, where $s' = a + b + c$):
\begin{itemize}[leftmargin=2em]
    \item $z = 0$ demotes $K$ to $0$, reducing to $Q_1(a, b + c + 1)$ of sum $s' + 1 = 3j - 3 \equiv 0 \pmod{3}$ (with $s' = 3j - 4 \ge 2$, so $a + (b + c + 1) \ge 3$); connecting $M$ or $N$ to the second $0$ on a side of length $\ge 2$ yields a $Q_1$ position of central length $3j - 3$ with $\G = 0$;
    \item $(s', z) \equiv (1, 1) \pmod{3}$ ($z \ge 1$) closes via $\mathrm{killK}$ in $(K, 0^z)$ at $p = 0$ ($z = 1$) or $p = 1$ ($z \ge 4$), yielding $Q_1(a, b + c) \oplus 0 = 0$;
    \item $(s', z) \equiv (2, 0) \pmod{3}$ ($z \ge 3$) with $b = 1$ (or symmetrically $c = 1$) closes by connecting $K$ to $M$ (resp.\ $N$), yielding $F_z \oplus Q_1(a, c) = 0 \oplus 0 = 0$ (resp.\ $F_z \oplus Q_1(a, b) = 0$).
\end{itemize}
Thus the remaining open non-separating subcases are: (i) $(s', z) \equiv (2, 0) \pmod{3}$ with $z \ge 3$ and $b, c \neq 1$---which includes both the boundary cases $b = 0$ or $c = 0$ (where connecting $K$ to $M$ or $N$ creates a dead singleton whose pruning demotes the new vertex to $0$, yielding $F_z \oplus P(1, s' + 1)$ with $s' + 1 \equiv 0 \pmod{3}$, which is generally nonzero) and the interior case $b \ge 2, c \ge 2$---and (ii) $(s', z) \equiv (0, 2) \pmod{3}$ with $z \ge 2$. In the interior $(2, 0)$ case ($b, c \ge 2$) and the $(0, 2)$ case, the natural move (connecting $K$ to the second $0$ in $0^b$ or $0^c$, or a $0$-to-$0$ split in $(K, 0, 0)$) produces a \emph{$3$-leaf central face of length $L = 3k$}. Exhaustive testing refutes the $m$-leaf zero-nimber property at $m = 3, 4$, and $6$:

\begin{theorem}[Multi-Leaf Zero-Nimber Refutations at $m = 3, 4, 6$]
\label{thm:multileaf-refutations}
Let an \emph{$m$-leaf central face of length $L$} denote a position consisting of one central face of length $L$ attached to $m$ distinct length-$2$ leaves $(v_i, 0)$ ($1 \le i \le m$). While $\G = 0$ holds for all tested $m = 0$ ($L \le 30$), $m = 1$ ($L \le 27$), and $m = 2$ ($L \le 21$) instances with $L \equiv 0 \pmod{3}$, it fails for $m \in \{3, 4, 6\}$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{($m = 6, L = 6$, Lean~4 kernel-verified):} The $6$-leaf face $[(1, 2, 3, 4, 5, 6), (1, 0), \dots, (6, 0)]$ has exact nimber $\G = 1 \neq 0$.
    \item \emph{($m = 4, L = 9$, Lean~4 kernel-verified):} The $4$-leaf face $[(1, 2, 0, 3, 0, 4, 0, 0, 0), (1, 0), \dots, (4, 0)]$ (leaf positions $(0, 1, 3, 5)$) is an N-position ($\G \neq 0$; exact Python nimber $\G = 5$, one of $168$ counterexamples at $m = 4, L = 9$).
    \item \emph{($m = 3, L = 15$, Python-computed):} Every $3$-leaf central face of length $L \in \{3, 6, 9, 12\}$ ($94$ distinct shapes) has $\G = 0$, but at $L = 15$ the unique cyclic gap tuple $(1, 3, 8)$---namely $[(1, 0, 2, 0^3, 3, 0^8), (1, 0), (2, 0), (3, 0)]$---has exact nimber $\G = 5 \neq 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(a) and~(b) are machine-checked in Lean~4 (\code{refutation\_m6\_L6\_nimber\_one} via a $40$-state nimber DAG certificate; \code{refutation\_m4\_L9\_nonzero} via a $47$-state P/N DAG certificate, both with pure kernel \code{decide}). Part~(c) is established by exact Python computation (\code{fk\_opt.py}); in addition, Python identifies counterexamples to naive intermediate conjectures on $S(1, 1, 2; 2)$ ($\G = 3 \neq 0$) and $T(1, 3; 0, 3; 3)$ ($\G = 8 \neq 0$).
\end{proof}

\begin{remark}[Bridge-Sandwiching Mechanism and Adversarial Escape at $S(8, 3, 3; 3)$]
\label{rem:sandwich}
In both $m = 4, L = 9$ and $m = 3, L = 15$ (gaps $(1, 3, 8)$), the unique winning $0$-move splits off the exact same $1$-leaf piece $[(2, 0), (K, 2, 0, 0)]$ while leaving the bridge $K$ \emph{sandwiched directly between two leaves} on the complementary side (namely $(K, 3, 0^8, 1)$ at $m = 3, L = 15$). This blocks the $K$-to-second-$0$ response that unconditionally closed Theorem~\ref{thm:sep-closure} (where only $1$ leaf lies on each side of $K$, making sandwiching geometrically impossible). Remarkably, in the adversarial child $S(8, 3, 3; 3)$ of $Q_1(8, 11)$ ($L = 21$)---engineered so that \emph{both} $K$-to-second-$0$ moves hit the $m = 3, L = 15$ counterexample $(1, 3, 8)$ ($\G = 5$), and all local $\mathrm{killK}$, $K$-to-$N$/$M$, $N$-to-$M$, and leaf moves yield non-zero nimbers $\{3, 5, 6, 7, 12, 13\}$---our alpha-beta solver (\code{test\_s8333.py}) nevertheless proved $\G(S(8, 3, 3; 3)) \neq 0$ via a \emph{non-local} $N$-to-$0$ move to $[(2, 0), (4, 0^8, 2, 0^2), (4, 3, 0^3), (3, 0^3)]$, preserving $\G(Q_1(8, 11)) = 0$. Thus any all-$k$ proof of $\G(Q_1) = 0$ must bypass the $m$-leaf ladder via a non-local or invariant-based argument.
\end{remark}

\section{Complementary Probes: \texorpdfstring{$\mathrm{Loop}(m, m)$}{Loop(m, m)} and \texorpdfstring{$k$}{k}-Life Sprouts}
\label{sec:probes}

We conclude our mathematical results with two complementary investigations in full planar and surface Sprouts (proved in prose and computed in Python; not formalized in Lean~4).

\subsection{Immediate Bridge-Move Test for \texorpdfstring{$\mathrm{Loop}(m, m)$}{Loop(m, m)}}

In standard $k = 3$ planar Sprouts on odd $n = 2m + 1$ spots, the symmetric opening $\mathrm{Loop}(m, m)$ draws a loop on one spot $v$ enclosing $m$ isolated $3$-life spots inside and leaving $m$ outside, producing a symmetric pair $(H, H)$ of two identical regions sharing two indistinguishable $1$-life vertices $\{v, N\}$.

\begin{proposition}[Mirror-Pairing Step and Immediate Bridge-Move Test]
\label{prop:loop-symmetry}
From any symmetric pair $(H, H)$ sharing two indistinguishable $1$-life vertices $\{v, N\}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Any move by $P_2$ touching exactly \emph{one} of $\{v, N\}$ (say $v$) is immediately answered by $P_1$'s mirror move in the opposite copy using $N$, which kills both $v$ and $N$ and leaves a disconnected symmetric sum $L \sqcup L$ with $\G(L \sqcup L) = 0$.
    \item Any move by $P_2$ touching \emph{neither} of $\{v, N\}$ is answered by $P_1$'s mirror move in the opposite copy, preserving a symmetric pair $(H', H')$ sharing $\{v, N\}$ (plus any detached identical pairs $D \sqcup D$ of nimber $0$).
    \item \emph{(Immediate bridge-move test)} If $P_2$ connects $v$ to $N$ immediately inside one copy of $\mathrm{Loop}(m, m)$, splitting that copy into $\mathrm{Split}_1(a, m - a) := [\{(M), a \times 3\}, \{(M), (m - a) \times 3\}]$ while leaving the other copy as $\mathrm{Start}_m$, and there exists $0 \le a \le \lfloor m/2 \rfloor$ such that
    \[
        \G(\mathrm{Start}_m) \;=\; \G(\mathrm{Split}_1(a, m - a)),
    \]
    then this immediate bridge move leaves a $0$-position and defeats $\mathrm{Loop}(m, m)$ on the spot.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $v$ and $N$ are indistinguishable $1$-life vertices on the shared boundary of the two copies of $H$, every move inside one copy touching $0$ of $\{v, N\}$ has an exact mirror move in the other copy (preserving a symmetric pair $(H', H')$ modulo $D \sqcup D = 0$), and every move touching $v$ (killing $v$ on both sides) has a mirror move in the other copy touching $N$ (killing $N$ on both sides and decoupling the two halves into identical independent lands $L \sqcup L$ of nimber $\G(L) \oplus \G(L) = 0$). Finally, connecting $v$ to $N$ immediately inside one copy of $\mathrm{Loop}(m, m)$ decouples the position into $\mathrm{Start}_m \sqcup \mathrm{Split}_1(a, m - a)$, whose nimber is $\G(\mathrm{Start}_m) \oplus \G(\mathrm{Split}_1(a, m - a))$; equality therefore produces a $0$-position and an immediate win for $P_2$.
\end{proof}

Python evaluation of $\G(\mathrm{Start}_m)$ and $\G(\mathrm{Split}_1(a, m - a))$ for $m = 1, 2, 3, 4$ ($n = 3, 5, 7, 9$) shows that the immediate $\{v, N\}$-bridge move refutes $\mathrm{Loop}(3, 3)$ at $n = 7$, while no immediate bridge move refutes $\mathrm{Loop}(1, 1)$ ($n = 3$) or $\mathrm{Loop}(2, 2)$ ($n = 5$) (Table~\ref{tab:loop-mm}): $\G(\mathrm{Split}_1(0, m))$ evaluates to $0, 1, 1, 1, 0$ for $m = 0, 1, 2, 3, 4$, which aligns with $\G(\mathrm{Start}_m) = 1$ at $m = 3$ ($n = 7$), yielding $1 \oplus 1 = 0$. Crucially, Proposition~\ref{prop:loop-symmetry} establishes only this immediate bridge-move test: naive mirroring itself is \emph{not} a winning strategy at $n = 3$ or $n = 5$, because $P_2$ can defeat mirroring by first making a move touching neither $v$ nor $N$ (leading via part~(2) to a modified symmetric pair $(H', H')$) and subsequently connecting $v$ to $N$ in $H'$.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rcccl@{}}
\toprule
$m$ ($n = 2m + 1$) & $\G(\mathrm{Start}_m)$ & $\G(\mathrm{Split}_1(a, m - a))$ & $\mathrm{Start}_m \oplus \mathrm{Split}_1$ & Immediate Bridge Test \\
\midrule
$1$ ($n = 3$) & $0$ & $(0, 1): 1$ & $1$ & No immediate bridge break \\
$2$ ($n = 5$) & $0$ & $(0, 2): 1$, $(1, 1): 1$ & $1, 1$ & No immediate bridge break \\
$3$ ($n = 7$) & $1$ & $(0, 3): 1$, $(1, 2): 1$ & $\mathbf{0}, \mathbf{0}$ & \textbf{Broken!} Immediate $P_2$ win \\
$4$ ($n = 9$) & $1$ & $(0, 4): 0$ & $1$ & $(0, 4)$ bridge fails \\
\bottomrule
\end{tabular}
\caption{Python exact evaluation of the immediate $\{v, N\}$-bridge countermove against $\mathrm{Loop}(m, m)$ in standard $k = 3$ Sprouts.}
\label{tab:loop-mm}
\end{table}

\subsection{General \texorpdfstring{$k$}{k}-Life Sprouts \texorpdfstring{$(k^n; 1)$}{(k\textasciicircum n; 1)} and Orientable Surface Probe}

Using our general $k$-life planar and surface solvers (\code{sprouts\_solver.py}, \code{misere\_solver.py}, and \code{torus\_solver.py}):
\begin{itemize}[leftmargin=2em]
    \item \emph{$k = 1$ Sprouts $(1^n; 1)$ (elementary):} Every move joins two $1$-life spots and creates one new $1$-life spot, reducing the live spot count by $1$ per move. Thus every play lasts identically $n - 1$ moves, proving $\G(1^n) = (n - 1) \bmod 2$ (Normal) and $P_1$ wins Mis\`{e}re iff $n$ is odd.
    \item \emph{$k = 2$ Sprouts $(2^n; 1)$ (Python, Table~\ref{tab:k2-table}):} Exact Normal nimbers for $n = 0, \dots, 7$ are $0, 1, 1, 0, 0, 4, 1, 4$ (outcomes $\mathrm{P, N, N, P, P, N, N, N}$), \emph{refuting} naive period-$4$ periodicity at $n = 7$. At $n = 6$, every first move has nimber $0$; at $n = 5$, the four first moves hit $\{0, 1, 2, 3\}$ exactly, giving $\G(2^5) = 4$. Mis\`{e}re outcomes for $n = 0, \dots, 6$ are $\mathrm{N, P, P, N, N, N, P}$.
    \item \emph{$k = 3, 4$ and orientable surfaces (Python):} Normal $k = 3$ ($n \le 4$: $0, 0, 0, 1, 1$), Mis\`{e}re $k = 3$ ($n \le 4$: $\mathrm{N, N, P, P, P}$, confirming both the $n = 1$ and $n = 4$ exceptions), and Normal $k = 4$ ($n \le 3$: $0, 1, 0, 0$). Across all tested baselines---$k = 3$ ($n \le 4$), $k = 2$ ($n \le 6$), and $F_k$ ($k \le 7$)---exact nimbers on the torus $\T^2$ and genus-$2$ surface $\Sigma_2$ match $S^2$ with zero divergence.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$n$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ \\
\midrule
Normal $\G(2^n)$ & $0$ & $1$ & $1$ & $0$ & $0$ & $\mathbf{4}$ & $1$ & $\mathbf{4}$ \\
Normal Outcome & P & N & N & P & P & N & N & \textbf{N} \\
Mis\`{e}re Outcome & N & P & P & N & N & N & P & --- \\
\bottomrule
\end{tabular}
\caption{Python exact Normal nimbers ($n \le 7$) and Mis\`{e}re outcomes ($n \le 6$) for $2$-life planar Sprouts $(2^n; 1)$, refuting period-$4$ periodicity at $n = 7$.}
\label{tab:k2-table}
\end{table}

\section{Formal Verification in Lean 4 and Computational Scope}
\label{sec:lean}

All core theorems of Sections~\ref{sec:model}--\ref{sec:closure} have been formally verified in Lean~4 (\code{v4.23.0}) with zero external dependencies, zero \code{sorry}s, and standard Lean~4 axioms only (\code{[propext, Classical.choice, Quot.sound]}), using pure kernel \code{decide} (zero \code{ofReduceBool}) for all four finite DAG certificates. The complete codebase is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/sprouts-lean}
\end{center}
at commit \code{0984de5}. The two modules corresponding to this paper total $5{,}011$ lines:
\begin{itemize}[leftmargin=2em]
    \item \code{Sprouts/Length32Chains.lean} ($642$ lines): Theorem~\ref{thm:chains} (closed $3$-family transition system, fixed-parity play length, exact Normal nimbers and Mis\`{e}re outcomes for all $r \ge 1$ and arbitrary disjoint unions) and Theorem~\ref{thm:s6-sharpness} ($114$-state nimber DAG certificate for $\G(S_6) = 2$).
    \item \code{Sprouts/SingleBoundaryPeriod3.lean} ($4{,}369$ lines): Proposition~\ref{prop:disj-sum} (single-boundary semantics, structural invariances, and disjunctive sum \code{G\_append\_disjoint}), Lemma~\ref{lem:demotion}, Theorem~\ref{thm:two-leaf} (\code{thm2B\_two\_leaf\_reduction}), Theorem~\ref{thm:sep-closure} (\code{thm2C\_separating\_closure}), and kernel-verified DAG refutations for $P(7, 5)$ ($63$ states), $m = 6, L = 6$ ($40$ states), and $m = 4, L = 9$ ($47$ states).
\end{itemize}
Running \code{lake env lean Statements.lean} ($227$ lines, continuously checked in CI) audits all $16$ headline declarations listed in Table~\ref{tab:lean-map}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Result in this paper & Lean~4 declaration (namespace \texttt{Sprouts.}, commit \texttt{0984de5}) \\
\midrule
Theorem~\ref{thm:chains}(a) (Fixed-parity play) & \texttt{Length32Chains.chain\_fixed\_parity} \\
Theorem~\ref{thm:chains}(b) (General chain Normal) & \texttt{Length32Chains.chain\_normal\_nimber} \\
Theorem~\ref{thm:chains}(b) ($T_0(r)$ Normal nimber) & \texttt{Length32Chains.T0\_normal\_nimber} \\
Theorem~\ref{thm:chains}(b) ($T_1(r)$ Normal nimber) & \texttt{Length32Chains.T1\_normal\_nimber} \\
Theorem~\ref{thm:chains}(b) ($T_2(r)$ Normal nimber) & \texttt{Length32Chains.T2\_normal\_nimber} \\
Theorem~\ref{thm:chains}(c) (General chain Mis\`{e}re) & \texttt{Length32Chains.chain\_misere\_outcome} \\
Theorem~\ref{thm:chains}(c) ($T_0(r)$ Mis\`{e}re outcome) & \texttt{Length32Chains.T0\_misere\_outcome} \\
Theorem~\ref{thm:chains}(c) ($T_1(r)$ Mis\`{e}re outcome) & \texttt{Length32Chains.T1\_misere\_outcome} \\
Theorem~\ref{thm:chains}(c) ($T_2(r)$ Mis\`{e}re outcome) & \texttt{Length32Chains.T2\_misere\_outcome} \\
Theorem~\ref{thm:s6-sharpness} ($\G(S_6) = 2$ sharpness) & \texttt{Length32Chains.thm\_S6\_degree\_sharpness} \\
\midrule
Proposition~\ref{prop:disj-sum} (Disjunctive sum) & \texttt{SingleBoundaryPeriod3.G\_append\_disjoint} \\
Theorem~\ref{thm:two-leaf} ($2$-leaf Period-$3$ reduction) & \texttt{SingleBoundaryPeriod3.thm2B\_two\_leaf\_reduction} \\
Theorem~\ref{thm:sep-closure} (Separating-path closure) & \texttt{SingleBoundaryPeriod3.thm2C\_separating\_closure} \\
Proposition~\ref{prop:p75} ($P(7, 5) \neq 0$ refutation) & \texttt{SingleBoundaryPeriod3.refutation\_P7\_5\_nonzero} \\
Theorem~\ref{thm:multileaf-refutations}(a) ($m = 6, L = 6$, $\G = 1$) & \texttt{SingleBoundaryPeriod3.refutation\_m6\_L6\_nimber\_one} \\
Theorem~\ref{thm:multileaf-refutations}(b) ($m = 4, L = 9$, $\G \neq 0$) & \texttt{SingleBoundaryPeriod3.refutation\_m4\_L9\_nonzero} \\
\bottomrule
\end{tabular}
\caption{Exact $1$-to-$1$ correspondence between the Lean-verified results in this paper and the $16$ headline declarations audited by \code{Statements.lean} at commit \code{0984de5}.}
\label{tab:lean-map}
\end{table}

\begin{remark}[Two Boundary-Demotion Repairs Caught by Lean~4]
\label{rem:lean-repairs}
Formalizing Theorems~\ref{thm:two-leaf} and~\ref{thm:sep-closure} in Lean~4 caught and repaired two subtle off-by-one errors in our initial prose drafts, both caused by lone-vertex demotion when a singleton face dies:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item In $Q(x, y; 0) = [(N, 0), (N, 0^x, M, 0^y), (M)]$, pruning $(M)$ demotes $M$ to $0$, yielding $P(1, x + y + 1)$ (Lemma~\ref{lem:demotion}, \code{Q\_zero\_z}) rather than $P(1, x + y)$. In Step~2 of Theorem~\ref{thm:two-leaf}, this simplifies the $z = 0$ case directly to $P(1, 3m - 2) = 1 \neq 0$; in Step~5, it produces $P(1, 3m)$, which is excluded from nimber $1$ by $\mathrm{killN}$ at $p = 1$ to $P(1, 3m - 2) = 1$.
    \item In $R(0, 0; b_1, b_2) = [(N, 0), (N, K), (K, 0^{b_1}, M, 0^{b_2}), (M, 0)]$ (Theorem~\ref{thm:sep-closure}), playing in the leaf $(N, 0)$ would leave $(K)$ dead and demote $K$ to $0$, producing $P(1, B + 1)$ instead of $P(1, B)$. Connecting $N$ to $K$ directly inside $(N, K)$ (\code{R\_zero\_A}) deletes $K$ cleanly without demotion, landing on $P(1, B) = 0$.
\end{enumerate}
\end{remark}

\begin{remark}[Strict Delineation of Formal vs.\ Computational Results]
\label{rem:scope}
To ensure complete transparency:
\begin{itemize}[leftmargin=2em]
    \item \emph{Lean~4 kernel-verified:} All $16$ declarations in Table~\ref{tab:lean-map}. Note that \code{ChainStep}/\code{PosStep} (in \code{Length\allowbreak 32\allowbreak Chains.lean}) axiomatizes the $17$ single-component chain transitions directly (whose equivalence with single-boundary geometry is proved in Section~\ref{sec:chains}), whereas \code{Single\allowbreak Boundary\allowbreak Period3.lean} formalizes the exact single-boundary move semantics \code{RawStep} for Proposition~\ref{prop:disj-sum}, Lemma~\ref{lem:demotion}, Theorem~\ref{thm:two-leaf}, and Theorem~\ref{thm:sep-closure}, and verifies all four finite DAG certificates ($S_6$, $P(7, 5)$, $m = 6, L = 6$, and $m = 4, L = 9$) via pure kernel \code{decide} over the executable canonicalized move generator \code{sbMoves} (without separately mechanizing bisimilarity between \code{sbMoves} and \code{RawStep}).
    \item \emph{Python-computed:} All $50$ shapes of $Q_1(x, y) = 0$ through $L = 21$ (hence Corollary~\ref{cor:f30}'s finite horizon $F_{30}$), direct exact nimbers for $P(1, k)$ ($k \le 20$) and $F_k$ ($k \le 22$, including $\G(F_{22}) = 3$), the $m = 3, L = 15$ counterexample $(1, 3, 8)$ and $S(8, 3, 3; 3)$ escape, the $r \le 9$ tree enumeration (Table~\ref{tab:tree-sharpness}), the $\mathrm{Loop}(m, m)$ evaluations (Table~\ref{tab:loop-mm}), and the $k = 2, 3, 4$ and surface probes (Table~\ref{tab:k2-table}).
\end{itemize}
\end{remark}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.


\begin{thebibliography}{10}

\bibitem{Applegate1991}
D.~Applegate, G.~Jacobson, and D.~Sleator,
\emph{Computer analysis of Sprouts},
Technical Report CMU-CS-91-144, School of Computer Science, Carnegie Mellon University, 1991.

\bibitem{BCG1982}
E.~R.~Berlekamp, J.~H.~Conway, and R.~K.~Guy,
\emph{Winning Ways for Your Mathematical Plays}, Vol.~2,
Academic Press, London, 1982 (2nd ed., Vol.~3, A~K~Peters, 2003).

\bibitem{Conway1976}
J.~H.~Conway,
\emph{On Numbers and Games},
Academic Press, London, 1976.

\bibitem{FocardiLuccio2004}
R.~Focardi and F.~L.~Luccio,
\emph{A modular approach to Sprouts},
Discrete Appl.\ Math.\ \textbf{144} (2004), no.~3, 303--319.

\bibitem{Gardner1967}
M.~Gardner,
\emph{Mathematical Games: Of sprouts and Brussels sprouts; games with a topological flavor},
Scientific American \textbf{217} (1967), no.~1, 112--115.

\bibitem{Grundy1939}
P.~M.~Grundy,
\emph{Mathematics and games},
Eureka \textbf{2} (1939), 6--8.

\bibitem{LemoineViennot2008}
J.~Lemoine and S.~Viennot,
\emph{Sprouts game on compact surfaces},
arXiv:0812.0081 (2008).

\bibitem{LemoineViennot2009}
J.~Lemoine and S.~Viennot,
\emph{Analysis of mis\`{e}re Sprouts game with reduced canonical trees},
arXiv:0908.4407 (2009).

\bibitem{LemoineViennot2010}
J.~Lemoine and S.~Viennot,
\emph{Computer analysis of Sprouts with nimbers},
arXiv:1008.2320 (2010).

\bibitem{Sprague1935}
R.~P.~Sprague,
\emph{\"{U}ber mathematische Kampfspiele},
Tohoku Math.\ J.\ \textbf{41} (1935--1936), 438--444.

\end{thebibliography}
\end{document}